\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172E41}
\definecolor{teal}{HTML}{006B63}
\definecolor{rust}{HTML}{9E4624}
\hypersetup{pdftitle={Can four hard tensors stay hard together?},
  pdfauthor={Dev Pratap Singh},pdfdisplaydoctitle=true,
  pdfkeywords={asymptotic tensor rank, asymptotic spectrum, geometric median, Steiner trees},
  colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal}
\makeatletter
\def\ps@paper{\def\@oddhead{\vbox{\hbox to\textwidth{\small\color{ink}Dev Pratap Singh\hfil\itshape Can four hard tensors stay hard together?}\vskip4pt\hrule height .3pt}}
  \let\@evenhead\@oddhead\def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\sect}[1]{\par\medskip\refstepcounter{section}\addcontentsline{toc}{section}{\thesection\space #1}%
{\noindent\large\color{ink}\bfseries \thesection\quad #1\par}\nobreak\smallskip}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Can four hard tensors stay hard together?\par}
\vspace{9pt}
{\large Dev Pratap Singh}\par
{\small 25 December 2026}
\end{center}
\begin{abstract}
Place a three-way tensor on each face of a tetrahedron, with every index of
dimension at most $D$, and bundle the three indices that meet at each vertex.
The four single-face bounds give asymptotic rank at most $D^{8/\sqrt3}$ for
the resulting four-way tensor. We conjecture that the joint exponent is four.
More generally, for $2m$ parties and one tensor on each set of $2m-1$ parties,
we conjecture that the product has asymptotic rank at most $D^{2m(m-1)}$, and
we show that this exponent cannot be lowered. Using Zhou's spectral geometry,
the conjecture is equivalent to an inequality, at every spectral point, between
a sum of geometric median costs and the price of a shared label. We prove this
inequality when the sites lie in a Euclidean plane and when the spectral hull
is a real tree. The first open Euclidean case compares the Steiner lengths of
the faces of a tetrahedron with its first intrinsic volume. The general upper
bound remains open.
\end{abstract}
{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 15A69. Secondary 68Q17, 52A40.\par
\par}
\medskip
\sect{Introduction}
\noindent Put a separate three-way tensor on each face of a tetrahedron. Each index has dimension at most $D$. At a vertex, bundle the three indices arriving there into one. We now have a four-way tensor
\[
 T=T_{ABC}\boxtimes T_{ABD}\boxtimes T_{ACD}\boxtimes T_{BCD},
\]
where each factor has a trivial index at the missing vertex. No indices are summed. The four arrays can be chosen independently over the same field.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.88]
\foreach \omit/\xx/\lab in {4/0/ABC,3/3.35/ABD,2/6.7/ACD,1/10.05/BCD}{
\begin{scope}[xshift=\xx cm]
\coordinate (p1) at (-1.07,0);\coordinate (p2) at (1.07,0);\coordinate (p3) at (0,1.8);\coordinate (p4) at (.08,.62);
\foreach \i in {1,2,3,4}{\foreach \j in {1,2,3,4}{\ifnum\i<\j
\ifnum\i=\omit\draw[black!23,dashed] (p\i)--(p\j);\else\ifnum\j=\omit\draw[black!23,dashed] (p\i)--(p\j);\else\draw[teal,thick] (p\i)--(p\j);\fi\fi\fi}}
\foreach \i/\name/\pos in {1/A/left,2/B/right,3/C/above,4/D/right}{
\ifnum\i=\omit\fill[rust] (p\i) circle(2pt);\else\fill[teal] (p\i) circle(2pt);\fi
\node[\pos,font=\scriptsize,inner sep=2pt,fill=white] at (p\i) {$\name$};}
\node at (0,-.55) {$T_{\lab}$};
\end{scope}}
\end{tikzpicture}
\caption{The four factors. In each one the party at the red vertex is missing.}\label{fig:faces}
\end{figure}

Write $\widetilde R(T)=\lim_{q\to\infty}R(T^{\boxtimes q})^{1/q}$ for asymptotic rank. The sharp universal single-face exponent is $2/\sqrt3$ by \cite{ACMV}. Multiplying four separate bounds gives $D^{8/\sqrt3}$, about $D^{4.619}$. We conjecture that the exact joint exponent is four.

\begin{conjecture}[Overlapping tensors]\label{conj}
For every field, every integer $D\ge2$ and every even number $n=2m\ge4$ of parties, take one tensor $T_{-i}$ on all parties except $i$ for each $i$, with each active dimension at most $D$. Then
\[
 \widetilde R\left(\mathop{\boxtimes}_{i=1}^{2m} T_{-i}\right)\le D^{2m(m-1)}.
\]
\end{conjecture}

\begin{proposition}[The exponent cannot be smaller]\label{lower}
For every field, every $D\ge2$ and every $m\ge2$ there are tensors $T_{-i}$ as in
Conjecture~\ref{conj} whose product has asymptotic rank exactly $D^{2m(m-1)}$.
\end{proposition}
\begin{proof}
Split the parties into two groups of $m$. Each factor has $m-1$ active parties on one side and $m$ on the other. Match the smaller side into the larger one. Put a $D$-dimensional identity matrix on each matched pair and a fixed vector on the unmatched party. The flattening across the common cut has rank $D^{m-1}$ per factor, and these ranks multiply, also in every power. Conversely, the product is a Kronecker product of $2m(m-1)$ identity matrices of size $D$ and fixed vectors, so its rank is at most $D^{2m(m-1)}$. This attains the conjectured exponent exactly.
\end{proof}

\lead{Results and scope}
The upper bound in Conjecture~\ref{conj} is open. Section~\ref{sec:geo} gives a
geometric reformulation, Section~\ref{sec:cases} proves the resulting inequality for two classes of
spectral configurations and Section~\ref{sec:tetra} describes the first open
Euclidean case with a numerical test. The two theorems in Section~\ref{sec:cases}
bound values at the named spectral points. They do not bound the rank of any
tensor. Statements about spectral points rest on the recent preprints
\cite{ACMV,YG,ZhouGraph,Zhou}, which as far as we know have not yet been peer
reviewed. We use them as stated and make no claim of priority.

\sect{One geometry must price every factor}\label{sec:geo}
\noindent A spectral point $\phi$ assigns a multiplicative value to tensors, normalized to give a diagonal tensor of size $D$ the value $D$. Spectral duality expresses asymptotic rank as the maximum of this value over $\phi$. The key constraint is easy to miss. An evaluation of a product uses the \emph{same} $\phi$ on every factor.

Use Zhou's spectral geometry \cite[Theorem 3.15 and Definition 3.17]{Zhou}. For every field and every normalized spectral point $\phi$, let $X=(x_1,\ldots,x_n)$ be its sites in the spectral hull, allowing coincidences. Put
\[
 F_i(X)=\min_{z\in X_\phi}\sum_{j\ne i} d(x_j,z),\qquad
 B(X)=\sum_{i=1}^n F_i(X).
\]
Each center $z$ can be chosen independently in the spectral hull $X_\phi$. The sites are shared. If $\delta(X)$ is the logarithmic price in base two of the binary diagonal on all sites, normalization means $\delta(X)=1$. In arbitrary scale the proposed geometric inequality is
\begin{equation}\label{ineq}
 B(X)\le 2m(m-1)\,\delta(X).
\end{equation}

\begin{proposition}[Equivalence]\label{equiv}
Fix a field and $m\ge2$. Conjecture~\ref{conj} holds for that field and that $m$
if and only if \eqref{ineq} holds at every normalized spectral point of $2m$ parties
over that field.
\end{proposition}
\begin{proof}
For each fixed $\phi$, the capacity formula \cite[Definition 3.22 and Theorem 3.23]{Zhou} identifies $F_i$ at unit price with the supremum of $\log_2\phi(T_{-i})/N$ at dimensions at most $2^N$ on the active parties and one at $i$. For a given $D$, take powers of a factor with dimensions at most $D$ and use $N=\lceil q\log_2 D\rceil$. Dividing by $q$ and letting $q$ grow shows that its logarithmic value is at most $F_i\log_2 D$. Add the inequalities and apply spectral duality \cite[Theorem 2.15]{Zhou}.

Conversely, fix a spectral point and approximate each supremum within $\varepsilon$ using a tensor at some integer scale $N_i$. Take a common multiple $N$ of the finitely many $N_i$ and raise each tensor to power $N/N_i$. Their product has logarithmic value at least $N(B(X)-n\varepsilon)$. Since $\phi$ is bounded by asymptotic rank, the proposed rank bound at $D=2^N$ implies \eqref{ineq} as $\varepsilon\downarrow0$. This argument also shows how a violating configuration would imply a tensor counterexample.
\end{proof}

\begin{remark}[The gap in the known single-format bound]
Yan and Gan \cite[Theorem 2.1]{YG} bound one weighted median at a time. For a face of order $2m-1$ their result at unit price gives
\[
 F_i\le \frac{(m-1)^2}{\sqrt{(m-1)^2-1/4}}>m-1.
\]
Summing these individual maxima leaves a gap. Even when every single maximum has a planar realization, those realizations can differ between faces. A proof needs to account for this incompatibility.
\end{remark}

\begin{remark}[A useful obstruction]
At four sites, the graph-tensor capacity on a face is half its perimeter by \cite[Theorem 3.23 and proof of Theorem 3.24]{Zhou}. The sum over faces is $\sum_{i<j}d(x_i,x_j)\le4\delta(X)$ by \cite[Lemma 3.2]{Zhou}. The triangle inequality ensures that no edge exceeds the half-perimeter. Thus a four-party counterexample is impossible when all four factors are graph tensors. For the complete graph tensor on four vertices, Zhou obtains exponent four \cite[Theorem 1.1]{ZhouGraph} and \cite[Corollary 5.19]{Zhou}.
\end{remark}

\sect{Two cases where the inequality holds}\label{sec:cases}
\begin{theorem}[Planar case]\label{planar}
In the Euclidean spectral plane, \eqref{ineq} holds for every $m\ge2$. Here $\delta$ is half the perimeter of the convex hull, with a segment counted twice in its perimeter. See \cite[Theorem 3.15(3) and the discussion following it]{Zhou}.
\end{theorem}
\begin{proof}
First assume all labels sit at vertices of the hull. Order them cyclically, listing repeated labels consecutively. Match each label to the one $m$ places ahead, denoted by $p(i)$. For the face missing $i$, choose $x_{p(i)}$ as center. This gives
\[
 B(X)\le\sum_{i=1}^{2m}\sum_{j\ne i}\|x_j-x_{p(i)}\|
 =2\sum_{i<j}\|x_i-x_j\|-2\sum_{\{i,j\}\,\mathrm{matched}}\|x_i-x_j\|.
\]
Project onto a line and cut at a level between the extreme projections. The smaller side has $s\le m$ consecutive labels in cyclic order, since a line cuts off a boundary arc of a convex polygon. All $s$ are matched across the cut. There are $s(2m-s)$ separated pairs, so the contribution of the cut to the right side is
\[
 2s(2m-s)-2s=2s(2m-1-s)\le 2m(m-1).
\]
The final inequality uses the integrality of $s$. Integrate over the cut level. Each pair contributes its projected distance. Then integrate over directions $0\le\alpha<\pi$ with measure $d\alpha/2$. Projected distances integrate to distances, and the projection range integrates to the semiperimeter by Cauchy's perimeter formula. This proves \eqref{ineq}, including the segment case by ordering its endpoints.

For a label away from the vertices, write it as a convex combination of vertices. The function $B$ is convex in the entire list, since interpolating two lists and their minimizing centers gives the convexity inequality by the triangle inequality. Replace every nonvertex label by a random vertex with the correct mean, keeping the original vertices. Jensen's inequality gives the desired bound since each new hull is unchanged. A singleton is immediate.
\end{proof}

\begin{theorem}[Tree case]\label{tree}
Inequality \eqref{ineq} also holds whenever the spectral hull is a real tree.
\end{theorem}
\begin{proof}
Subdivide the finite subtree spanned by the labels at branch points and labels. A tree median minimizes the contributions of all edges at once. Indeed, at a median each component after its removal holds at most half the mass, as follows by moving a short distance toward any heavier component. Thus an edge contributes its length times the smaller label count on its two sides.

For an edge splitting off $s\le m$ labels, the sum of smaller counts after all deletions is $(2m-1)s$ if $s<m$, and $2m(m-1)$ if $s=m$. Either value is at most $2(m-1)s(2m-s)/m$. For $s<m$, it suffices to check $s=m-1$, which reduces to $m\ge2$. Multiply by edge lengths and sum. Copositivity in \cite[Lemma 3.2]{Zhou} tested on the all-ones vector now gives
\[
 B(X)\le\frac{2(m-1)}m\sum_{i<j}d(x_i,x_j)
 \le\frac{2(m-1)}m\,m^2\delta(X).\qedhere
\]
\end{proof}

\sect{The next test is an ordinary tetrahedron}\label{sec:tetra}
\noindent The first Euclidean case left by the planar proof is a tetrahedron with four affinely independent vertices. For a face $f$ write $S(f)$ for the minimum sum of distances to its vertices. This is the length of the shortest Steiner tree of that triangle. For an edge $e$ let $\ell_e$ be its length and $\theta_e$ the angle in radians between the two outward unit face normals.

The first intrinsic volume of a tetrahedron is $\sum_e\ell_e\theta_e/(2\pi)$. For example, in the parallel-body formula the sectors along the edges contribute $\sum_e\ell_e\theta_e r^2/2$, while the quadratic coefficient is $\pi$ times the first intrinsic volume. In the Euclidean realization this intrinsic volume is the shared-label price \cite[discussion following Theorem 3.15]{Zhou}. Thus \eqref{ineq} becomes the following question in classical geometry.

\begin{question}\label{q:tetra}
Does every nondegenerate tetrahedron satisfy
\[
 \sum_{f} S(f)\le\frac2\pi\sum_{e}\ell_e\theta_e\,?
\]
\end{question}

\noindent A violation would disprove the tensor conjecture. A proof would settle the four-party Euclidean case. General spectral hulls can still have other geometries.

\lead{Two checks on the constant}
For a regular tetrahedron, the ratio of the left side to the right side is $\pi/(\sqrt3\arccos(-1/3))\approx0.9493$. With two labels at each end of a unit segment every face costs one and the shared price is one. Perturbing the labels into two close pairs in three dimensions shows that the constant cannot be decreased, even among nondegenerate tetrahedra.

\lead{Numerical search}
For a face with sides $a\le b\le c$ and area $A$, the cost is $a+b$ if $c^2\ge a^2+b^2+ab$. Otherwise it is $\sqrt{(a^2+b^2+c^2+4\sqrt3 A)/2}$ by the $120^\circ$ angles at the Fermat point. The ancillary script defines the sampling families and uses these formulas and outward dihedral angles in double precision. It fixes seed 1729.

\begin{table}[htbp]
\centering
\caption{Largest observed ratio of the left side to the right side in Question~\ref{q:tetra}.}\label{tab:search}
\medskip
\begin{tabular}{lrr}
\toprule
Sampling family & Trials & Largest observed ratio\\\midrule
Independent Gaussian points & 100,000 & 0.98425821\\
Randomly rescaled axes & 100,000 & 0.99567366\\
Two tight pairs & 100,000 & 0.99998417\\
\bottomrule
\end{tabular}
\end{table}

These tests give no general bound. One possible next step is to quantify the slack gained by using the Fermat point on each face when an opposite-pair matching fails to cross a balanced cut.

\lead{Acknowledgments}
The author used Astra for computations and drafting.

\lead{Data and code}
The script used for the numerical search and its output are in the ancillary files.

\end{document}